\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=0.93in,vmargin=0.81in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Disproof of Einstein’s Term-by-Term Comparison in Brownian Motion},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Brownian motion, Einstein, heat kernel, Hermite functions, Laguerre polynomials, Lean 4}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\allowdisplaybreaks[2]
\title[Einstein's term-by-term comparison in Brownian motion]{A Disproof of Einstein's\\ Term-by-Term Comparison in Brownian Motion}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026. \quad\href{https://doi.org/10.5281/zenodo.25730384}{doi:10.5281/zenodo.25730384}}
\IfFileExists{\jobname.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{"\jobname.zip"} >>} file {"\jobname.zip"}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Brownian.zip) /UF <FEFF0041002000440069007300700072006F006F00660020006F0066002000450069006E0073007400650069006E201900730020005400650072006D002D00620079002D005400650072006D00200043006F006D00700061007200690073006F006E00200069006E002000420072006F0077006E00690061006E0020004D006F00740069006F006E002E007A00690070> /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Brownian.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in this PDF and accompanies the paper on \href{https://doi.org/10.5281/zenodo.25730384}{Zenodo}.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}

\begin{abstract}
In 1905 Einstein claimed that each surviving term in his Brownian-motion expansion is very small compared with its predecessor. We disprove this claim when the comparison is required at every order for a fixed positive time step, however small. At an inflection point of the Gaussian density the second-order term vanishes while the fourth does not. For Gaussian displacements the series still converges absolutely for $0<\tau<t$, and a tail bound justifies first-order truncation. For any fixed $\tau>0$, we prove in Lean 4 with Mathlib that the ratios of successive term magnitudes are unbounded if and only if $x\ne0$ and $\pi^2Dt/x^2$ is irrational. In that case, for every $M>0$, infinitely many terms are more than $M$ times as large in magnitude as their nonzero predecessors.
\end{abstract}
\maketitle\vspace{-10pt}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{The comparison}

In \S4 of his 1905 paper [1, p. 557], Einstein expands the spatial density under an integral against a symmetric law of displacements. The odd powers vanish. Of the remaining terms he writes that ``jedes folgende gegen das vorhergehende sehr klein ist'' (each is very small compared with the preceding one). Keeping two terms, he obtains the diffusion equation on p. 558.

At fixed orders with nonzero coefficients, successive ratios tend to zero with the step size. Can one small step work at every order? Haggstrom [2, eqs. (20)--(24)] examined the first comparison. We consider all orders at a fixed point.

Fix a diffusion coefficient $D>0$ and time $t>0$. Write the Gaussian density of unit mass and the integrated term of degree $2n$ as
\[
\begin{aligned}
G_t(x)&=(4\pi Dt)^{-1/2}\exp\!\left(-\frac{x^2}{4Dt}\right),\\
A_n(x,t,\tau)&=\frac{G_t^{(2n)}(x)}{(2n)!}
 \int_{\mathbb R}h^{2n}G_\tau(h)\,dh. \end{aligned}\tag{1}
\]
Here $n$ starts at zero and derivatives are spatial. Einstein retains $A_0$ and $A_1$. Defining each term separately avoids interchanging summation and integration.

\begin{thm}
Fix $D,t>0$. For every $x\in\mathbb R$ the series $\sum_{n\ge0}|A_n|$ converges when $0<\tau<t$. For every $\tau>0$, the condition
\[
x\ne 0\qquad\text{and}\qquad \frac{\pi^2 Dt}{x^2}\notin\mathbb Q \tag{2}
\]
is necessary and sufficient for
\[
\limsup_{\substack{n\to\infty\\ A_n\ne0}}
 \left|\frac{A_{n+1}}{A_n}\right|=\infty. \tag{3}
\]
Explicitly, (3) means that for every $M>0$ and $N\in\mathbb N$ some $n\ge N$ satisfies $0<M|A_n|<|A_{n+1}|$. If (2) fails, all ratios with nonzero denominator are bounded at that point.
\end{thm}

\noindent\textbf{The arithmetic of $\boldsymbol{\pi^2}$.}
At $x=\sqrt{Dt}$ the quantity in (2) is $\pi^2$, and the ratios are unbounded. At $x=\pi\sqrt{Dt}$ it is $1$, and the ratios stay bounded. The exceptional set is countable and independent of $\tau$.

\section{The first discarded term}

Einstein assumes very small displacements on p. 556 and derives a Gaussian law on p. 558. The following counterexample also works for bounded jumps.

Put $b=x^2/(4Dt)$ and $r=\tau/t$. For $x\ne0$ let $g_b(s)=\exp(-bs^2)$. Define
\[
a_n(b,r)=\frac{1}{n!}\left(\frac{r}{4b}\right)^n g_b^{(2n)}(1).
\]
\begin{lem}
For $b>0$ the following identities hold.
\[
\begin{aligned}
A_n&=(4\pi Dt)^{-1/2}a_n(b,r),\\
a_1&=e^{-b}r(b-\tfrac12),\\
a_2&=\tfrac18e^{-b}r^2(4b^2-12b+3). \end{aligned}\tag{4}
\]
\end{lem}

\begin{proof}
The Gaussian moment in (1) is $(2n)!(D\tau)^n/n!$. Evaluating the positive half of the integral by the substitution $u=h^2/(4D\tau)$ gives the gamma integral, and the gamma recurrence gives the stated value. Differentiate the identity $G_t(xs)=(4\pi Dt)^{-1/2}g_b(s)$ at $s=1$. The two displayed coefficients follow by differentiation.
\end{proof}

At $x^2=2Dt$ the term $A_1$ vanishes while $A_2=-r^2G_t(x)/4$. Replacing the two Gaussian moments by any finite second and positive finite fourth moments preserves the zero and the strict negative sign. The density at time $t$ is still Gaussian in this comparison.

Both terms can also be nonzero. For $r,M>0$ put $b=\tfrac12+\min\{\tfrac14,r/(8M)\}$. Then $4b^2-12b+3\le-2$, so (4) gives $a_1>0$ and $a_2<-Ma_1$. This point may depend on $M$. Theorem 1 fixes it once and for all.

\section{Two orders at a common frequency}

The following estimate controls errors in absolute value even near a zero of a Hermite function. Throughout this section the variable $s$ ranges from 0 to 1.

\begin{lem}
Suppose $u(0)=1$, $u'(0)=0$ and
\[
u''+k^2u=p(s)u,\qquad p(s)=Cs^2+H,
\quad 0\le C\le B,\quad |H|\le B,\quad k>8B>0.
\]
Then $|u(1)|\le2$ and $k|u(1)-\cos k|\le8B$. If $\cos k=0$, then
\[
\left|k\sin k\,u(1)-\left(\frac C6+\frac H2\right)\right|
 \le \frac{16B^2+B}{k}. \tag{5}
\]
\end{lem}

\begin{proof}
Write $c=\cos(ks)$, $d=\sin(ks)$ and set
\[
P=ku c-u'd,\qquad J=ku d+u'c.
\]
Then $P'=-pud$ and $J'=puc$, with $P(0)=k$ and $J(0)=0$. If $Y$ is the maximum of $|u|$ on the interval, the mean value theorem bounds both $|P-k|$ and $|J|$ by $2BY$. Since $ku=Pc+Jd$, we have $k|u-c|\le4BY$. Thus $Y\le1+4BY/k$, giving $Y\le2$ and $k|u-c|\le8B$.

For the first correction put $W=k\{J-Cs^3/6-Hs/2\}-pdc/2$. Then $c^2+d^2=1$ gives
\[
W'=k(u-c)pc-Csdc,\qquad |W'|\le16B^2+B.
\]
Now $W(0)=0$. At $s=1$ the assumption $\cos k=0$ removes the boundary product and gives $J(1)=k\sin k\,u(1)$. The mean value theorem proves (5).
\end{proof}

For fixed $b>0$ define the scaled Hermite functions
\[
h_0(s)=e^{-bs^2/2},\qquad h_{j+1}=bs h_j-h_j'.
\]
Differentiation and induction give
\[
\begin{aligned}
g_b^{(j)}(s)&=(-1)^j e^{-bs^2/2} h_j(s),\\
h_j''(s)&=\{b^2s^2-(2j+1)b\}h_j(s),\\
h'_{2n}(0)&=0,\qquad h_{2n+2}(0)=-(4n+2)b\,h_{2n}(0).
\end{aligned}
\]
Indeed, if $u''=(b^2s^2-c)u$, then $v=bsu-u'$ has derivative $(b+c-b^2s^2)u+bsu'$ and satisfies the same equation with $c$ replaced by $c+2b$. In particular all the even central values are nonzero. Define
\[
u_n(s)=\frac{h_{2n}(s)}{h_{2n}(0)},\qquad
S_n=\frac{(r/(4b))^n}{n!}e^{-b/2}h_{2n}(0).
\]
Then
\[
a_n=S_nu_n(1),\qquad
\frac{S_{n+1}}{S_n}=-r\frac{n+1/2}{n+1}. \tag{6}
\]
First take $k^2=(4n+1)b$ in Lemma 3, with $C=B=b^2$ and $H=0$. For all sufficiently large $n$ we obtain $|u_n(1)|\le2$. Equation (6) gives $|S_n|\le r^n|S_0|$, proving absolute convergence for $r<1$ at $x\ne0$. For the ratio assertion we instead choose one $k$ for both $n$ and $n+1$.

\section{The arithmetic of \texorpdfstring{$\pi^2$}{π²} and the choice of order}

The positive zeros of $\cos k$ occur at $k=\pi(m+1/2)$. Comparing their squares with $(4n+1)b$ brings in $\pi^2/(4b)=\pi^2Dt/x^2$. Its irrationality lets us choose how close the correction in (5) comes to zero.

\begin{lem}
If $\alpha$ is irrational, the values $\alpha(m+1/2)^2$, with $m$ running over any tail of the nonnegative integers, are dense modulo one.
\end{lem}

\begin{proof}
This is a special case of Weyl's theorem [3]. We give the direct argument used in the formal proof. Write $Q(m)=\alpha(m+1/2)^2$. Fix an integer $q\ge2$. By density of irrational rotations choose nonnegative integers $d_i$ such that $2q\alpha d_i$ tends to $1/q$ modulo one. Pass to a subsequence along which $\alpha(qd_i)^2+\alpha qd_i$ tends modulo one to a number $\beta$. For each fixed $m$,
\[
Q(m+qd_i)-Q(m)\longrightarrow\beta+m/q\pmod1.
\]
Choose $s$ beyond the required starting index with $0<w\le1/q$ and $w$ congruent to $\beta+s/q$ modulo one. This is possible because $s$ can run through a complete residue system. For every $m=s+qj$ the change above tends to the same $w$. Hence the closure of the values on this progression is taken into itself by translation by $w$. Indeed, each value plus $w$ is a limit of values on the progression, and translation is continuous. The closure therefore contains $Q(s)+\ell w$ for every nonnegative integer $\ell$. The first turn of these points has gaps at most $w$ on the circle. Let $q$ increase.
\end{proof}

\begin{proof}[Proof that (2) implies (3)]
Fix $M>0$ and $N\ge0$.
By (6) it suffices to make $u_n(1)$ small and nonzero while keeping the next value large relative to it. Let
\[
\begin{aligned}
k_m&=\pi(m+\tfrac12),\qquad H_n=k_m^2-(4n+1)b,\\
F_n&=\frac{b^2}{6}+\frac{H_n}{2}
=2b\left\{\frac{\pi^2}{4b}(m+\tfrac12)^2-n\right\}
  +\frac{b^2}{6}-\frac b2 . \end{aligned}\tag{7}
\]
Choose $\varepsilon=\min\{b/4,rb/(8M)\}$. Since $\pi^2/(4b)$ is irrational, Lemma 4 supplies arbitrarily large $m$ and integers $n$ satisfying $|F_n-2\varepsilon|<\varepsilon/2$. Since $H_n=2F_n-b^2/3$ stays bounded, (7) forces $n$ to grow with $m$. Take $n\ge N$. At this same frequency $H_{n+1}=H_n-4b$ and $F_{n+1}=F_n-2b$. Both $|H_n|$ and $|H_{n+1}|$ are bounded by $B=b^2+10b$. Take $m$ large enough that $k_m>8B$ and the right side of (5) is below $\varepsilon/2$.

Apply (5) to both normalized functions with $C=b^2$. Writing $w=k_m\sin k_m$ gives
\[
\varepsilon<w u_n(1)<3\varepsilon,\qquad
w u_{n+1}(1)<3\varepsilon-2b<-b.
\]
The first inequality certifies a nonzero denominator before division. Equation (6) now gives
\[
\left|\frac{A_{n+1}}{A_n}\right|
  >\frac r2\frac{b}{3\varepsilon}\ge\frac43 M>M .\qedhere
\]
\end{proof}

\section{The converse}

\begin{proof}[Completion of the proof of Theorem 1]
At $x=0$, the central-value recurrence in \S3 applied with parameter $1/(4Dt)$ and the moment in Lemma 2 give $A_0=G_t(0)>0$ and
\[
 A_{n+1}=-r\frac{2n+1}{2n+2}A_n.
\]
All denominators are nonzero. The ratios in absolute value are less than $r$ and tend to $r$, giving absolute convergence for $r<1$.

Now let $x\ne0$ and $\alpha=\pi^2/(4b)=p/q$ with $p,q$ positive integers. The obstruction to (3) comes from the first correction in (5). For every pair of integers $m,n\ge0$, (7) gives
\[
 F_n=\frac{b}{2q}\left(\frac{qb}{3}+j\right),\qquad
 j=p(2m+1)^2-q(4n+1)\in\mathbb Z. \tag{8}
\]
Since $b=q\pi^2/(4p)$ is irrational, the distance from $qb/3$ to the integers is positive. Thus $|F_n|\ge d>0$ uniformly in $m,n$. Here one uses the irrationality of $\pi^2$, which follows, for example, from the transcendence of $\pi$.

We show why this gap controls \emph{every} sufficiently large order. Put $\lambda=\sqrt{(4n+1)b}$, $B=b^2+4b$ and $v_j=u_j(1)$. Apply Lemma 3 at the same frequency $\lambda$ with $H=0$ for order $n$ and $H=-4b$ for order $n+1$. Once $\lambda>8B$ we have
\[
 \lambda|v_n-\cos\lambda|\le8B,\qquad
 \lambda|v_{n+1}-v_n|\le16B. \tag{9}
\]
Suppose $\lambda|v_n|<1$. For $\lambda\ge\pi/2$ choose a nearest cosine zero $z=\pi(m+1/2)$ with $m\ge0$. Then $|z-\lambda|\le\pi/2$. The chord bound for sine on $[0,\pi/2]$ gives
\[
 \frac{2}{\pi}|z-\lambda|\le|\sin(z-\lambda)|
 =|\cos\lambda|\le\frac{1+8B}{\lambda}.
\]
Consequently $H_n=z^2-\lambda^2$ is bounded independently of $n$, since $z+\lambda\le3\lambda$ for large $n$. We can therefore apply (5) at $z$ with a single larger bound in place of $B$. As $z\to\infty$, its error is eventually below $d/2$. By (8), $z|v_n|\ge d/2$.

Since $z\le2\lambda$, both cases give $\lambda|v_n|\ge c=\min\{1,d/4\}$ for all sufficiently large $n$. Now (6) and (9) yield
\[
 \left|\frac{A_{n+1}}{A_n}\right|\le r\left(1+\frac{16B}{c}\right).
\]
The finitely many earlier defined ratios do not affect boundedness. The set where (2) fails is exactly $\{0\}\cup\{\pm\pi\sqrt{Dt/s}:s\in\mathbb Q_{>0}\}$, independently of $\tau$.
\end{proof}

\section{Consecutive Laguerre polynomials}

\begin{prop}
For $b>0$, write $L_n=L_n^{(-1/2)}(b)$. Then
\[
 \limsup_{\substack{n\to\infty\\L_n\ne0}}
 \left|\frac{L_{n+1}}{L_n}\right|=\infty
 \quad\Longleftrightarrow\quad \frac{\pi^2}{4b}\notin\mathbb Q .
\]
\end{prop}
\begin{proof}
The raising rule and the differential equation in \S3 give
\[
 h_{j+2}(1)=2b h_{j+1}(1)-2(j+1)b h_j(1).
\]
Eliminating the odd indices, write $h_{2n}(1)=(-4b)^n n!\,e^{-b/2}P_n$. Then $P_0=1$, $P_1=1/2-b$ and
\[
 (n+1)P_{n+1}=(2n+\tfrac12-b)P_n-(n-\tfrac12)P_{n-1}\quad(n\ge1).
\]
These are the Laguerre initial values and recurrence [4, \S18.9], so $P_n=L_n$. This recovers the Hermite--Laguerre identity [4, \S18.7]. Thus $a_n=e^{-b}(-r)^nL_n$. Set $r=1$ in the ratio assertion of Theorem 1, choosing $x=2\sqrt{bDt}$.
\end{proof}

\section{What remains valid}

\begin{prop}
For each $b>0$ there is a finite constant $C_b$ such that
\[
\sum_{n\ge2}|a_n(b,r)|\le C_b r^2\qquad (0<r\le1/2).
\]
\end{prop}

\begin{proof}
Absolute convergence at $r=1/2$ was proved in \S3. Since $a_n(b,r)=(2r)^n a_n(b,1/2)$, take $C_b$ equal to four times the absolute tail from $n=2$ at $r=1/2$.
\end{proof}

The tail bound holds even when $A_1=0$. The failure of pairwise comparison leaves the diffusion equation and Einstein's mean-square displacement law intact.

\smallskip\noindent\textbf{The first increase.}
Take $b=1$ and $r=1/100$. Then $|A_{n+1}/A_n|<1$ for $0\le n<6544$, but
\[
 4.7643<|A_{6545}/A_{6544}|<4.7644.
\]
For an exact check, put $Y_n=2^n n!L_n^{(-1/2)}(1)$. Then $Y_0=1$, $Y_1=-1$, and
\[
 Y_{n+1}=(4n-1)Y_n-2n(2n-1)Y_{n-1}\quad(n\ge1).
\]
Compare $|Y_{n+1}|$ with $200(n+1)|Y_n|$ by integer arithmetic. The terms themselves are tiny. For $n\ge16$, $\sqrt{4n+1}>8$, so Lemma 3 and (6) give $|a_n|\le2\cdot100^{-n}$. Both terms at the first increase thus have magnitude at most $2\cdot10^{-13088}$ in units of $G_t(0)$.

\smallskip\noindent\textbf{Related work.}
Chung [7, (5) and Corollary 1] proves convergence for initial data bounded by a Gaussian once the time exceeds the Gaussian time scale. Here convergence for $r<1$ also follows from the generating function [4, (18.12.13)]. For fixed $b>0$, the leading oscillatory approximation [4, 5] has a small absolute error after normalization. Near a cosine zero the leading term can be as small as that error. Dividing the two leading terms then gives no reliable estimate of the ratio. Equation (5) isolates the next term, whose distance from zero is decisive in (8). The ratio theorem of Deaño, Huertas and Marcellán [5, Theorem 3] excludes $[0,\infty)$. Gonçalves, Oliveira e Silva and Steinerberger [6, Proposition 4] compare signs at two radii for one degree. Proposition 5 fixes the radius and varies the degree.

\smallskip\noindent{\footnotesize\textbf{Formal verification.}
Lean 4.37.1 and Mathlib verify \texttt{Brownian.classification} via \texttt{physical} and \texttt{bounded}. The file also proves \texttt{origin}, \texttt{all\_absolute}, \texttt{generic}, \texttt{lag\_classification}, \texttt{corrected}, \texttt{first\_increase} and \texttt{size\_example}. The axiom checks use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. \leanarchive\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}